\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hmargin=27mm,vmargin=25mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{153D47}
\definecolor{link}{HTML}{006660}
\hypersetup{colorlinks=true,urlcolor=link,linkcolor=link,citecolor=link,
 pdftitle={Sharp probe thresholds for binary matrix and tensor queries},pdfauthor={William Bergamo},
 pdfsubject={Astra Papers 023. Preprint. Partial Lean verification. No peer review.}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf{1}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\repo}{\href{https://github.com/bugduino/astra-papers/tree/main/papers/023-sharp-probe-bounds}{Study 023 repository}}
\allowdisplaybreaks[1]
\fancypagestyle{opening}{\fancyhead{}}
\begin{document}
\thispagestyle{opening}
\begin{center}
{\Large\bfseries\color{ink} Sharp probe thresholds for binary matrix\\[3pt]
and tensor queries\par}
\medskip
{\large William Bergamo}\\[2pt]
Independent Researcher \quad $\cdot$ \quad 31 December 2026\\[2pt]
{\small Preprint v1 \quad $\cdot$ \quad Partial Lean verification \quad $\cdot$ \quad No peer review}
\end{center}
\begin{abstract}
Store a uniform binary $n\times n$ matrix in any fixed invertible linear
coordinates, with $r$ additional bits computed arbitrarily from the matrix
and read for free. Queries are independent uniform vectors over $\F_2$.
With $r=o(n)$ the sharp probe fractions are $1/4$ for the bit $u^\top Mv$
and $1/2$ for the entire vector $Mv$. Below these fractions by any fixed
amount, the scalar correlation or the probability of a completely correct
vector within budget is exponentially small in $n$. For every fixed
$\eta>0$ and $r\le(1-\eta)n^2$, constant scalar advantage requires
$\Omega_\eta(n^3/(n+r))$ expected primary bit probes, even with adaptive
randomized access. This removes a logarithmic loss for arbitrary advice.
For fixed-order tensors the sharp fraction for contracting $h$ factors is
$2^{-h}$. The proof combines Fourier projection on advice classes with
bounds on the number of independent coefficient vectors that survive
random contraction.
\end{abstract}

\section{How many stored bits must be read?}
A server holds a binary matrix $M$. A query specifies a set of rows and
a set of columns. Return the parity of the entries at their intersections.
Writing $u,v$ for the two indicator vectors makes the answer $u^\top Mv$
over $\F_2$. With independent fair choices the selected rectangle covers
a quarter of the matrix on average. If we want the parity in \emph{each}
row for the selected columns, the answer is $Mv$ and the natural reading
cost doubles.

For example, let $u=(1,0,1,0)^\top$ and $v=(0,1,1,0)^\top$. Four entries
give the single bit. Eight give all four row answers. Now allow the
server to replace every stored entry by a parity of entries, provided
the whole change of coordinates is invertible. Give it a small cache of
arbitrary functions of the matrix, including nonlinear ones. After looking
at the cache and the query, it may choose the first bit to read, use the
answer to choose the next, and so on. Could it regularly save a fixed
fraction of those four or eight probes as the dimensions grow?

We show that the two natural fractions are sharp. More generally, we
give a tradeoff between the size of the cache and the cost of predicting
even one bit. The challenge is that different queries on the same matrix
may follow different paths and exploit the same cached information.

\subsection{Access model}
Let $x\in\F_2^m$ be the primary bits. For a matrix, $m=n^2$ and
$x=D\,\mathrm{vec}(M)$ for any invertible binary linear map $D$ chosen
independently of the data and query. The data are uniform, so $x$ is
uniform too. The reader knows $D$, the query and $A(x)\in\{0,1\}^r$.
Preprocessing may choose any function $A$ before the query is sampled.
The reader may compute without limit. Its only further access to the
data is through probes of $x$. Charge the number $T$ of \emph{distinct}
positions read, even if some are read repeatedly.

All query vectors are independent, uniform and independent of the data.
Randomness independent of both is allowed, including shared coins in
preprocessing and reading. We may fix all tapes before the analysis and
average afterwards. A data-dependent description of a basis cannot be
supplied as additional free information.

For a bit $b$ use sign $(-1)^b$. Let $G_t$ be the returned sign if the
reader answers within $t$ probes, and zero otherwise, including on
abstention. Write
\[
  \rho_t=\E[(-1)^b G_t]
  =\Pr[\text{correct within }t]-\Pr[\text{incorrect within }t].
\]
Replacing a missing answer by a fair guess gives success
$(1+\rho_t)/2$. For a vector, success requires the entire vector
within budget. All cutoffs may be rounded down.

\begin{theorem}[Matrix queries]\label{th:mat}
For every fixed $0<\varepsilon<1/4$, if $r=o(n)$ then
\begin{align*}
 |\rho_{(1/4-\varepsilon)n^2}|&\le 2^{-\Omega_\varepsilon(n)}
       &&\text{for } u^\top Mv,\\
 \Pr[\text{correct }Mv,\ T\le(1/2-\varepsilon)n^2]
       &\le 2^{-\Omega_\varepsilon(n)}.
\end{align*}
The second assertion holds for all $0<\varepsilon<1/2$.
In ordinary coordinates truncating just above the respective fractions
by any fixed amount gives success tending to one.

For $0<\eta<1$ fixed and $r\le(1-\eta)n^2$, there is $a_\eta>0$ such that
\[
 t\le a_\eta\,\frac{n^3}{n+r}
 \quad\Longrightarrow\quad
 |\rho_t|\le 2^{-\Omega_\eta(n)}.
\]
Thus any fixed positive scalar advantage requires expected cost
$\Omega_\eta(n^3/(n+r))$, where the implicit constant also depends on
the advantage.
\end{theorem}

For a reader correct whenever it answers, $\rho_t$ is exactly its
probability of answering within budget. For a general reader this
quantity can be small because of cancellation. No assertion about
accuracy on expensive paths is needed.

\subsection{Comparison with earlier work}
Chakraborty, Kamma and Larsen \cite[Theorem 1.3 and Section 5]{CKL}
treat this one-bit problem over $\F_2$ with the entries of $M$ available
and arbitrary redundancy. Their displayed tradeoff is
$tr=\Omega(n^3/\log n)$ for $n\le r\le n^2/64$, and
$t=\Omega(n^2/\log n)$ below $n$. Their proof also considers small
average error. Their Boolean semiring results concern a different
operation. In the systematic linear model Natarajan Ramamoorthy and
Rashtchian \cite[Theorems 1 and 2]{RR} obtain the log-free order
through rigidity of rank-one queries. Their input length is our $n^2$.
An exact decoder with linear advice works on affine classes. A parity
constant on a nonempty leaf there lies in the span of the advice
forms and probed coordinates. A nonlinear bit such as $x_1x_2$ can
instead leave a class of three points in a two-dimensional cube.
The affine argument no longer applies.

Theorem~\ref{th:mat} gives the log-free order for arbitrary free
advice, in every invertible linear coordinate system, and controls
average prediction advantage. The two sharp leading fractions concern
the smaller regime $r=o(n)$. We make no matching upper-bound claim
for the whole tradeoff. The lifting theorem of Garg et al.\
\cite[Theorem 1.1]{G} gives general systematic lower bounds using
min-entropy. Its premise of $2r$ bits of answer min-entropy needs at
least $2r$ queries for binary answers. Its direct input-length divided
by query-count scale is then at most $n^2/(2r)$ for $r>0$.
Our argument uses the structure of the individual parities.

\subsection{Tensors and the proof idea}
Fix $d\ge1$. The data are now a uniform array with dimensions
$n_1,\ldots,n_d$, total size $m=\prod_i n_i$ and minimum side
$n=\min_i n_i\to\infty$. Identify arrays with vectors in a fixed order.
Choose $h$ specified factors and contract each with an independent
uniform binary vector. This sums over those indices with coefficients
given by the product of the selected vector entries. The result is
an array on the remaining factors, or a bit if $h=d$.

\begin{theorem}[Tensor queries]\label{th:tensor}
Under the same storage rules, for $r=o(n)$ and fixed
$0<\varepsilon<2^{-h}$, use $t=(2^{-h}-\varepsilon)m$.
For $1\le h<d$ the probability of the entire correct array within $t$
is $2^{-\Omega_{d,\varepsilon}(n)}$ or smaller. For $h=d$ the same
bound holds for $|\rho_t|$. The fraction $2^{-h}$ is sharp.

For each fixed $0<\eta<1$, when $r\le(1-\eta)m$ the scalar correlation
is $2^{-\Omega_{d,\eta}(n)}$ or smaller for
$t\le a_{d,\eta}mn/(n+r)$ with $a_{d,\eta}>0$.
\end{theorem}
Theorem~\ref{th:mat} is the case $d=2$. There is no bounded aspect
ratio requirement. In ordinary coordinates the fraction read exactly
is the product of the fractions of ones in the $h$ vectors. Its mean
is $2^{-h}$ and it concentrates there by the binomial tail bound and
a union bound over the fixed number of factors. This proves sharpness
from above, including the matrix example.

Here are the two ingredients of the converse.
\begin{enumerate}
\item Fix the advice. A short transcript specifies a subcube. Its
indicator has low Fourier degree. For several queries on the same
input we will pay for the advice classes once, and reduce the problem
to bounding the mass of a translated Hamming ball for a sum of query
frequencies.
\item Viewing each output coordinate as a form, contract its coefficients
with the first query vector. Many labels can still be grouped into
disjoint independent lists. We establish this by arranging Frobenius
powers in blocks and tracking the vanishing order of minors. Repeating
the argument yields the sharp fractions. For the larger advice range a
second induction estimates a moment of sums of simple tensors.
\end{enumerate}
Bhrushundi et al.\ \cite[Theorem 3.4 and Lemma 3.6]{B} study zero
sums and subspace incidence for random simple tensors. Here we need
mass in a large ball after arbitrary linear mixing. Even a maximum
atom bound $2^{-\Omega(kn)}$ for $k=o(n)$ would not by itself control
a ball containing $2^{\Theta(n^2)}$ points in the matrix case.

\section{Charging arbitrary advice once}\label{sec:fourier}
For $y,x\in\F_2^m$ put $\chi_y(x)=(-1)^{\langle y,x\rangle}$ and
$\widehat H(y)=\E_x H(x)\chi_y(x)$ under uniform measure. The characters
are orthonormal since a nonzero binary linear form is fair. They form a
basis by their number. Fourier degree is the largest Hamming weight
$\wt(y)$ in the support, with the zero function allowed at every degree.

Suppose a query $q$ asks for the sign $\chi_{f(q)}(x)$. For the scalar
tensor problem,
\[
 f(q)=D^{-\top}(v_1\otimes\cdots\otimes v_d).
\]
In particular the map on frequencies is invertible. For $k$ independent
queries and a radius $s$ let
\[
 p_k(s)=\max_{z\in\F_2^m}
 \Pr\left[\wt\left(z+\sum_{j=1}^k f(q_j)\right)\le s\right].
\]
The center is fixed before sampling. Here $f$ and $p_k$ are defined
conditional on a single choice of the tapes, in particular the same
$D$ for all $k$ queries. For a randomized reader the lemma below
applies tape by tape, or with any common upper bound on $p_k$.

\begin{lemma}[Projection on advice classes]\label{lem:projection}
For $k=1$ or any positive even $k$,
\[
               |\rho_t|\le \big(2^r p_k(kt)\big)^{1/(2k)} .
\]
\end{lemma}
\begin{proof}
Fix the tapes. For a fixed query and guessed advice value $a$, keep
the transcripts ending in a bit within cost $t$ that are feasible
with this advice. Each specifies a cylinder in the whole cube, fixing
at most $t$ distinct bits. Two different such transcripts must disagree
at a first branching probe, so these cylinders are disjoint even off
the advice class. This argument places no halting requirement on a
reader running with inconsistent advice.

Put the transcript's sign on its cylinder and zero elsewhere, giving
$G_{q,a}$ on the whole cube. It agrees with $G_t$ on the class.
A cylinder indicator is a product of at most $t$ factors
$(1\pm\chi_{e_i})/2$, where $e_i$ is a coordinate unit vector. Thus
$G_{q,a}$ has degree at most $t$ and absolute value at most one.

Write $B(x)=\E_q\chi_{f(q)}(x)G_t(x,q)$.
For a fixed query tuple put $f=\sum_j f(q_j)$ and
$H_a=\prod_j G_{q_j,a}$. The latter has degree at most $kt$ since
multiplication adds frequencies in $\F_2^m$. Conditional independence
at a single fixed $x$ gives
\[
 \E_x B(x)^k=\E_{q_1,\ldots,q_k}
     \sum_a \E_x \one_{\{A=a\}}(x)\chi_f(x)H_a(x).
\]
Multiplication by $\chi_f$ translates the Fourier coefficients.
Parseval and Cauchy--Schwarz bound each inner summand in absolute
value by
\[
  \left(\sum_{y:\,\wt(y+f)\le kt}
            \left|\widehat{\one_{\{A=a\}}}(y)\right|^2\right)^{1/2},
\]
since $\E H_a^2\le1$. Apply Cauchy--Schwarz over the advice values
and tuples, using counting measure for the former and probability
for the latter. We obtain
\[
 \left|\E_x B(x)^k\right|^2
 \le 2^r p_k(kt)\sum_{a,y}
          \left|\widehat{\one_{\{A=a\}}}(y)\right|^2
 = 2^r p_k(kt).
\]
The equality follows because the classes partition the cube.
Use $\rho_t=\E B$ on this tape and Jensen's inequality for even $k$,
or take $k=1$ directly. Average the uniform bound over tapes.
\end{proof}

The factor $2^r$ enters only once. The $k$ tests share the same $x$
and the same class. In particular we never multiply success probabilities
averaged over the inputs in a class.

\section{Independent lists after contraction}\label{sec:lists}
The main algebraic step concerns independent forms on several blocks.
This extra generality lets us contract a group of terms in one tensor
factor and pass the new blocks to the next factor.

Let $g,a,b\ge1$. Take $\ell>0$ linearly independent labels
$M_i=(M_{i1},\ldots,M_{ig})$, each entry an $a\times b$ matrix over
$\F_2$. For $1\le s\le b$, draw independent uniform binary
$b\times s$ matrices $X_1,\ldots,X_g$. The contracted label is
\[
                   V_i=(M_{i1}X_1,\ldots,M_{ig}X_g).
\]
Let $N_L$ be the largest number of labels covered by $L$ disjoint
lists such that the $V_i$ in each list are linearly independent over
$\F_2$. Empty lists are allowed. The lists may be chosen after the
contraction. For example, with $g=s=1$ and the matrix units as labels,
every selected column produces a copy of the $a$ standard unit
vectors. Exactly $a\,\wt(X_1)$ labels are covered with $L=b$.

\begin{lemma}[Contraction]\label{lem:packing}
The following estimates are uniform in $g$ and the original labels.
\begin{align}
 \Pr[N_b<(1/2-\delta)\ell]
     &\le 2^{-\delta^2\ell/(2a)}
       &&(s=1,\ 0<\delta<1/2),\label{eq:one}\\
 \Pr[N_L<\ell/4]
     &\le \min\{8/11,\,2^{-s\ell/(64a)}\}
       &&(L=\lceil 2b/s\rceil).\label{eq:many}
\end{align}
\end{lemma}

We use the following form of polynomial counting. Its advantage is
that different polynomials may be used on different components without
a union bound over the choices. Appendix~\ref{app:cut} proves it, including
the multiplicity estimates at singular points.

\begin{lemma}[Repeated cuts on a grid]\label{lem:cut}
Let $E$ be a $q$-element subset of an algebraically closed field $K$,
and $\mathcal B\subseteq E^v$. Fix $1\le p\le v$ and $U>0$.
Suppose that for every prime ideal $P\subset K[z_1,\ldots,z_v]$
of codimension less than $p$ there is $f\notin P$ of degree at most
$D_0$ with $\ord_x f\ge U$ for every $x\in\mathcal B$. Here the order
is the lowest total degree of a nonzero term in $f(x+z)$.
Then
\[
                  |\mathcal B|/q^v\le (D_0/(qU))^p .
\]
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:packing}]
Use a binary basis of $E=\F_{2^s}$ to encode the $s$ bits of each
row of $X_j$ by a single field element. Thus our random point consists
of $g$ vectors $z_j\in E^b$, uniform on a grid of $v=gb$ coordinates.
Work over an algebraic closure $K$ of $E$. Fix a prime $P$ of
codimension $e$, and first work in the fraction field of the quotient
by $P$, with $z_j$ denoting the coordinate residues.

\paragraph{Rank at a generic point.}
Let $b-\kappa_j$ be the dimension over $\F_2$ of the span of the
entries of $z_j$. Bases selected within these spans together generate
the fraction field over $K$. Its transcendence degree is $gb-e$, so
$\sum_j\kappa_j\le e$. Map a label to the concatenation
$W_i=(M_{ij}z_j)_j$. The map on the full binary label space has
kernel dimension $a\sum_j\kappa_j$.

For a vector $W$ write $W^{[u]}$ for entrywise $2^u$-th powers.
The matrix with rows
\[
          (W_i^{[0]},W_i^{[1]},\ldots,W_i^{[b-1]})
\]
has rank at least $\ell-ae$ over the fraction field. Indeed, expand
each entry in its block's chosen binary basis. For any $w$ independent
basis elements $\xi_l$ in one block, the square matrix
$(\xi_l^{2^u})_{l,\,0\le u<w}$ is invertible. A column dependence
would give a nonzero additive polynomial of degree at most $2^{w-1}$
vanishing on their $2^w$ binary combinations. Thus the powers recover
all the binary coefficients by separate column operations in each
block and output position. Binary matrix rank is unchanged by field
extension.

\paragraph{Certifying many lists.}
Choose an integer $c\ge1$ with $Lc\ge b$ and use the first $Lc$
powers. Take a nonzero minor of size $j\ge\ell-ae$.
Group its columns by the $L$ consecutive intervals of $c$ powers.
A Laplace expansion gives a partition of the chosen row labels among
these groups for which every group minor is nonzero. In group $u$
starting at power index $uc$, replace the powers by their counterparts
starting at zero. The old determinant was the $2^{uc}$-th power
of the new one. Injectivity suffices here, even if the fraction
field is imperfect.

Lift the resulting determinants to the polynomial ring by using the
original variables and multiply them. The product $f$ lies outside
$P$ and has degree at most $j\,2^{c-1}\le\ell\,2^{c-1}$.
At a grid point a binary dependence of contracted labels persists
in every Frobenius power. Hence the sum of the specialized ranks of
these minors over $E$ is at most $N_L$, by choosing independent
binary sublists within the groups. A square determinant has order at
least its specialized nullity. Constant invertible row operations
make that many rows vanish at the point, and each determinant term
uses every row. Orders add upon multiplication. Therefore
\[
                       \ord_x f\ge j-N_L(x).
\]

\paragraph{Two parameter choices.}
For \eqref{eq:one} take $c=1$, $L=b$ and
$p=1+\lfloor\delta\ell/(2a)\rfloor$. For $e<p$ we have
$j\ge(1-\delta/2)\ell$. On failure the order is at least
$(1+\delta)\ell/2$. Lemma~\ref{lem:cut} gives $(1+\delta)^{-p}$
as an upper bound. Use $\log_2(1+\delta)\ge\delta$.

For \eqref{eq:many} take $c=\lceil s/2\rceil$ and
$p=1+\lfloor\ell/(16a)\rfloor$. Then $j\ge15\ell/16$ and on failure
the order is at least $11\ell/16$. Both choices of $p$ lie between
one and $gb$ because $\ell\le gab$. The base of the power in
Lemma~\ref{lem:cut} is now at most
\[
           (16/11)2^{c-1-s}\le \min\{8/11,2^{-s/4}\}.
\]
For the second inequality use $c\le(s+1)/2$ and $(16/11)^4\le8$.
Since $p\ge\ell/(16a)$ the claim follows.
\end{proof}

\section{The sharp fractions}\label{sec:sharp}
For a full output, the coefficient arrays of the $m$ primary bits
are the columns of $D^{-1}$ reshaped as tensors. They form a basis.
The rows of $D^{-\top}$ in the scalar frequency formula are these
same arrays. Contracting them computes the coefficients left after
the corresponding query vectors have been fixed.

\begin{lemma}[Successive contractions]\label{lem:successive}
Start with any basis of the $m$-dimensional tensor space. After
contracting $h$ specified factors with independent uniform vectors,
put $L_h$ equal to the product of the contracted dimensions, with
$L_0=1$. For fixed $0<\alpha<2^{-h}$, except with probability
$2^{-\Omega_{d,\alpha}(n)}$, at least
$(2^{-h}-\alpha)m$ labels can be covered by $L_h$ disjoint lists,
each independent after contraction.
\end{lemma}
\begin{proof}
Start with one list. At any step fix the history and its chosen lists
before revealing the next vector. Let $L$ be the current list budget,
$b$ the next dimension and $a$ the product left after this step.
Then $Lab=m$. Use $\delta=\alpha/4$. Lists of size less than
$\delta m/L$ cost at most $\delta m$ labels altogether. For each
other list apply \eqref{eq:one} with one block, using the next vector
for every list. The probability of failure for each is at most
$2^{-\delta^3 b/2}$ since $\ell\ge\delta ab$. By linearity, the
expected total size of failing large lists is at most
$m2^{-\delta^3 n/2}$. Markov's inequality bounds the probability
of losing more than $\delta m$ this way by
$\delta^{-1}2^{-\delta^3 n/2}$. This avoids a factor of $L$, which
could be arbitrarily large relative to $n$.

If the covered count was $S$, the new count is at least
$(1/2-\delta)(S-2\delta m)\ge S/2-2\delta m$ on success, in at most
$Lb$ lists. The accumulated loss is at most $4\delta m$ by summing
the geometric series. A union bound over the $h$ stages proves the
lemma. Lists can always be chosen by a fixed tie-breaking rule.
\end{proof}

\paragraph{All remaining entries.}
For $h<d$, apply Lemma~\ref{lem:successive} with $\alpha=\varepsilon/2$.
On its good event, after any transcript of cost
$t\le(2^{-h}-\varepsilon)m$, the unprobed columns of the output map
have rank at least
\[
           \frac{\varepsilon m}{2L_h}\ge\frac{\varepsilon n}{2}.
\]
Indeed at least $\varepsilon m/2$ covered labels remain, and the
largest remaining list is independent. We now use the leaf-counting argument of Garg et al.\
\cite[proof of Lemma 2.5]{G}. For one advice value and a feasible
terminal transcript, temporarily ignore the advice constraint. On the full cylinder the unread bits are uniform,
so a specified array answer has probability at most
$2^{-\varepsilon n/2}$ by the size of a linear fiber. Intersecting
the correct portion with the advice class can only reduce its mass.
Sum over the disjoint cylinders for this advice value, then over at
most $2^r$ values. Adding the exceptional probability proves the
full-output assertion when $r=o(n)$.

\paragraph{One bit.}
Leave a shortest side for last and set $R=m/n$. After $d-1$
contractions retain at least $(2^{1-d}-\varepsilon)m$ labels in
$R$ lists by Lemma~\ref{lem:successive}. For $d=1$ the original
basis suffices. For any fixed shift $z$, the final uniform vector
makes the bits of $f(q)+z$ independent and fair \emph{within}
each list. Let $S_j$ be the sum of their signs in list $j$.
Weight at most $(2^{-d}-\varepsilon)m$ would force
$\sum_j S_j\ge\varepsilon m$. Conditional on the earlier choices,
H\"older's inequality and $\cosh x\le\exp(x^2/2)$ give
\[
 \E\exp\left(\theta\sum_j S_j\right)
 \le \prod_{j=1}^R(\E\exp(\theta R S_j))^{1/R}
 \le\exp(\theta^2 Rm/2).
\]
Using $\theta=\varepsilon/R$ bounds the conditional probability by
$\exp(-\varepsilon^2 n/2)$. This and the exceptional probability
bound $p_1(t)$ uniformly over centers. Apply
Lemma~\ref{lem:projection} at $k=1$ to finish the small-advice proof.

\begin{corollary}[Expected cost at prescribed success]\label{cor:cost}
Let $r=o(n)$. Over allowed bases and readers with fixed success at
least $p$, the infimum of $\E T/m$ is
$(2p-1)2^{-d}+o(1)$ for a binary answer with $1/2<p\le1$,
and $p\,2^{-h}+o(1)$ for the full array with $0<p\le1$ and $h<d$.
\end{corollary}
\begin{proof}
Take the cutoff from Theorem~\ref{th:tensor}. Above it each run
contributes at most one to correlation or success. Thus the probability
of exceeding the cutoff is at least $2p-1-o(1)$ or $p-o(1)$ respectively.
Multiply by the cutoff and then let $\varepsilon$ decrease to zero.
Conversely use ordinary coordinates and answer exactly with probability
$2p-1$ or $p$ respectively. Otherwise guess a fair bit or return an
arbitrary array without probes.
\end{proof}

\section{Sums of queries in arbitrary coordinates}\label{sec:moment}
For more advice we need several queries in Lemma~\ref{lem:projection}.
To control the sum of their frequencies we prove a stronger inductive
statement. It allows arbitrary subsets of independent forms and
independent copies of the input space. These two features are needed
even when the final application uses one copy and a full basis.

Order the sides so that $n_d=n$, and keep $R=m/n$. In each of $g$
copies take the sum of $k\ge1$ independent simple tensors
$v_1\otimes\cdots\otimes v_d$ with independent uniform factors,
including zero. All copies are independent. Denote the direct sum
of the resulting arrays by $Q$. Let $A$ consist of $\ell$ independent
binary linear forms on the entire direct sum. The forms can mix copies.

\begin{lemma}[Exponential moment]\label{lem:moment}
Put $c_d=2^{5-8d}$ and $\lambda=\min\{k/R,1\}$. For every fixed shift
$z\in\F_2^\ell$,
\begin{align}
  \E\,2^{-\lambda\wt(AQ+z)}
      &\le 2^{-c_d\lambda\ell}, \label{eq:moment}\\
  \Pr[\wt(AQ+z)\le c_d\ell/2]
      &\le 2^{-c_d\lambda\ell/2}. \label{eq:ball}
\end{align}
\end{lemma}
\begin{proof}
For a vector $y$ choose independent selector bits in $S$ with
one-probability $(1-2^{-\lambda})/2$. Multiplication over coordinates
gives
\[
          2^{-\lambda\wt(y)}=\E_S\chi_S(y).
\]
On a uniform simple tensor any character has nonnegative mean.
Conditional on all but its last factor the mean is either zero or
one. The same nonnegativity holds on independent sums, on independent
blocks and after a linear map. Consequently the shift can be dropped
for an upper bound on the moment, as can any number of independent
summands while keeping $\lambda$ fixed. This uses the moment, without
assuming monotonicity of ball probabilities. Reduce $k>R$ to $R$.

For $d=1$ the vector $AQ$ is uniform, $\lambda=1$ and the mean
is $(3/4)^\ell$. The case $\ell=0$ is trivial. For the induction
let $d\ge2$ and $1\le k\le R$. Put
\[
       b=n_1,\qquad a=m/b,\qquad s=\min(b,k),\qquad h=\lfloor k/s\rfloor.
\]
Here $h$ counts groups of summands. We have $k/2\le sh\le k$ and
$h\le R/b$ since $b$ divides $R$ and $k\le R$. Retain $h$ groups
of $s$ summands per copy.

\paragraph{First use of H\"older.}
In one group fix the first-factor vectors $X$, one $b\times s$
matrix in each copy. Contracting the coefficient arrays of $A$ with
these vectors gives an array of forms $A_X$ on $gs$ copies of the
remaining tensor space, precisely the contraction in Section~\ref{sec:lists}.
Let $T'$ have one independent simple tensor in each smaller copy and set
\[
 F_X(S)=\E_{T'}\chi_S(A_XT')\in[0,1].
\]
The conditional character mean for the retained terms is the product
of $F_{X_j}(S)$ for $h$ independent choices $X_j$. Apply H\"older
on the \emph{selector}, then independence of the choices, to get
\begin{align}
 \E\,2^{-\lambda\wt(AQ+z)}
 &\le \E_{X_1,\ldots,X_h}\prod_{j=1}^h
               (\E_S F_{X_j}(S)^h)^{1/h} \notag\\
 &=\left[\E_X
       \big(\E_{Q'}2^{-\lambda\wt(A_XQ')}\big)^{1/h}\right]^h .
 \label{eq:groups}
\end{align}
Here $Q'$ has $h$ independent summands in each smaller copy.
Indeed raising $F_X$ to the $h$-th power uses independent draws
of $T'$ with the \emph{same} $X$, and averaging over $S$ returns
the exponential. This is what makes the induction work when $k>b$.

\paragraph{Second use of H\"older.}
Let $L=\lceil 2b/s\rceil$. On the good event of \eqref{eq:many},
choose $L$ disjoint independent lists of sizes $\ell_j$ totaling
at least $\ell/4$. Denote their forms by $A_j$. All dropped
coordinates contribute nonnegative weight. H\"older on $Q'$ gives
\[
 \E_{Q'}2^{-\lambda\wt(A_XQ')}
 \le\prod_{j=1}^L
    \big(\E_{Q'}2^{-L\lambda\wt(A_jQ')}\big)^{1/L}
 \le 2^{-c_{d-1}\lambda'\ell/(4L)},\qquad
 \lambda'=\frac{h}{R/b}.
\]
Indeed $\lambda'\le1$ and $L\lambda\ge\lambda'$ by $Ls\ge b$ and
$sh\le k$. The minimum side is still $n$, so $\lambda'$ is the
parameter in the induction hypothesis. Only the forms within a list
must be linearly independent. Their random values need not be independent.

\paragraph{Averaging good and bad contractions.}
Write $v=s\ell/R$, $t_0=c_{d-1}/12\le1/64$.
Since $L\le3b/s$, the inner $h$-th root in \eqref{eq:groups} is
at most $2^{-t_0v}$ on success and at most one otherwise. Failure
has probability at most $\min\{8/11,2^{-v/64}\}$ since $a\le R$.
Its contribution matters when $\ell$ is small.

Set $u=t_0v$. For $u\ge2$ the mean of the root is at most
$2\cdot 2^{-u}\le 2^{-u/2}$. For $0\le u\le2$, the success
probability is at least $1/4$. Concavity of $1-2^{-u}$ gives a bound
\[
       1-(1-2^{-u})/4\le 1-3u/32\le2^{-3u/32}.
\]
Use the latter exponential in both ranges and raise to $h$ in
\eqref{eq:groups}. As $sh\ge k/2$, the exponent gained is at least
$c_{d-1}k\ell/(256R)$. This proves \eqref{eq:moment}. Apply Markov's
inequality to the exponential to obtain \eqref{eq:ball}.
\end{proof}

\section{The tradeoff for arbitrary advice}\label{sec:larger}
Take $g=1$, $A=D^{-\top}$ and $\ell=m$ in Lemma~\ref{lem:moment}.
Put $c=c_d$. If $k$ is positive and even and $kt\le cm/2$, then
\begin{equation}\label{eq:trade}
  |\rho_t|\le 2^{(r-c\min(kn,m)/2)/(2k)}
\end{equation}
by Lemma~\ref{lem:projection}. For $r\le cm/4$ take the least even
$k\ge\max\{2,4r/(cn)\}$. We have $k\le R+2\le3R$ and
$r\le c\min(kn,m)/4$. Thus \eqref{eq:trade} is at most
$2^{-cn/24}$. Also $k\le (4/c)(1+r/n)$, so
\[
                   \frac{cm}{2k}\ge \frac{c^2}{8}\frac{mn}{n+r}.
\]
For larger $r$, even the zero-radius estimate in \eqref{eq:ball}
loses too much in the exponent. We next show that sufficiently many
summands give nearly uniform point probabilities.

\begin{lemma}[Point probabilities]\label{lem:atom}
For $d\ge2$ there is an even integer $C=C(d)\ge2$ so that for one
copy and $k=CR$,
\[
               |2^m\Pr[Q=y]-1|\le2^{-R}
               \qquad\text{for every }y\in\F_2^m .
\]
\end{lemma}
\begin{proof}
Flatten $Q$ as the product of an $R\times k$ matrix whose columns
are independent simple tensors on the first $d-1$ factors, and an
independent uniform $k\times n$ matrix of last factors. For a subspace
of codimension $j\ge1$ in the first space, the membership probability
of one column is at most
\[
                        2^{-c'\max(1,nj/R)}
\]
for a constant $c'>0$ depending only on $d$. Indeed apply
\eqref{eq:moment} at order $d-1$, with one term and $j$ independent
annihilators. The smaller problem has minimum side at least $n$
and total size $R$, and the exponential equals one on membership.
For the constant bound, a nonzero multilinear form of order $d-1$
equals one with probability at least $2^{-(d-1)}$. This follows
inductively by making one nonzero coefficient of its last vector
evaluate to one and then using a fair last bit.

Let $J$ be the deficiency of the first matrix from row rank $R$.
If $J\ge j$, some $R-j$ columns span all the columns, padding a basis
if needed. For each fixed set of indices, condition on those columns
and apply the membership bound to the remaining independent ones.
There are at most $\binom{CR}{R}\le(eC)^R$ choices. Therefore
\[
 \Pr[J\ge j]\le (eC)^R 2^{-c'(C-1)\max(R,nj)}
       \le 2^{-3R-2nj},\qquad 1\le j\le R,
\]
on taking $c'(C-1)\ge5+\log_2(eC)$. The conditional probability
of $y$ is exactly $2^{-m}$ for $J=0$ and at most $2^{-m+nJ}$
otherwise. The scaled absolute deviation is bounded by
$\sum_{j=1}^R2^{nj}\Pr[J\ge j]\le2^{-R}$.
\end{proof}

\paragraph{Completion of Theorem~\ref{th:tensor}.}
Take $k=CR$ as in Lemma~\ref{lem:atom}, or $k=2$ if $d=1$, when the
sum is already uniform and $R=1$. An invertible linear change preserves
the pointwise upper bound. Let $H_2(x)=-x\log_2 x-(1-x)\log_2(1-x)$,
extended by continuity. For $0\le x\le1/2$ a binary ball of radius
$xm$ contains at most $2^{mH_2(x)}$ points. Under independent bits
of mean $x$ about its center each such point has mass at least
$2^{-mH_2(x)}$. Hence for $kt\le m/2$,
\[
       |\rho_t|\le\left[(1+2^{-R})
                   2^{r-m+mH_2(kt/m)}\right]^{1/(2k)} .
\]
For $cm/4<r\le(1-\eta)m$ we have $mn/(n+r)\le4n/c$. Choose a
positive $a_{d,\eta}\le c^2/8$ so small that
$x=4Ca_{d,\eta}/c\le1/2$ and $H_2(x)\le\eta/2$, using $C=2$ for
$d=1$. At $t\le a_{d,\eta}mn/(n+r)$ the exponent after taking the
root is at most $(1-\eta m/2)/(2CR)=-\Omega_{d,\eta}(n)$.
This completes the proof in every range. For success $1/2+\gamma$
of a total bit answer, $2\gamma\le|\rho_t|+\Pr[T>t]$. Thus
$\E T\ge t(2\gamma-|\rho_t|)$, giving the stated expected lower bound.

\paragraph{A full-output consequence.}
The same larger-advice cutoff also makes the probability of a completely
correct cheap partial contraction exponentially small. Given its answer,
contract the remaining factors against fresh independent uniform vectors
and return the resulting bit, with zero sign for a missing answer.
The scalar correlation on a fixed answered run, averaged over these
extra vectors, equals the mean character of its error array. It is
one for zero error and nonnegative for every error by averaging the
last vector first. Thus this scalar correlation dominates the original
cheap success probability. This reduction alone would lose the sharp
fraction for partial contraction in Section~\ref{sec:sharp}.

\paragraph{Scope.}
Caching $r$ ordinary entries and skipping them when encountered
gives expected cost $(m-r)2^{-h}$, since each entry is selected
with probability $2^{-h}$. This elementary bound matches the order for
$r=O(n)$. For $n\ll r\le(1-\eta)m$ our bounds do not determine the
optimal cost. At $r=m$ one may store the entire input in the free
bits. A single query-dependent advice bit could also give the answer.
A nonlinear bijection of the primary bits falls outside the proof,
which relies on linearity to obtain a parity for each query. The
results concern static bit probes with specified storage. They do
not give a general circuit lower bound or decide P versus NP.

\section*{Verification and contributions}
The \repo{} contains the source, reproducible finite tests and a map
from the statements here to Lean 4.19.0. Lean checks 13 named results,
including a finite projection inequality under the coefficient
hypotheses, the energy identity for a partition given an orthogonal
transform, and parts of the cost and exponent arguments. The reader
reduction, the polynomial and rank arguments, the probability estimates
and the main theorems as a whole rely on the written proofs. Finite
checks exercise examples and possible failure modes.

William Bergamo directed the investigation, designed and refined the
prompts, redirected the research and requested verification. OpenAI
Astra developed the mathematics, drafted the paper and wrote the
verification code under his direction. A separate AI review challenged
the results. No human proof check is reported. This preprint has not
been peer reviewed.

\appendix
\section{Polynomial counting with multiplicity}\label{app:cut}
We prove Lemma~\ref{lem:cut}. The idea is to keep a budget for global
degrees and a separate weight at every grid point. A cut multiplies
the first by at most its degree and the second by at least its order
at the point. At singularities it matters that the same list of
components works for both estimates.

Write $S=K[z_1,\ldots,z_v]$ and let $\mathfrak m_x$ be the ideal
of a point $x$. For an ideal $I$ define
\[
  H_I(N)=\dim_K\operatorname{im}(S_{\le N}\longrightarrow S/I),
  \qquad
  L_I(x,N)=\dim_K S/(I+\mathfrak m_x^N).
\]
Here $S_{\le N}$ consists of polynomials of total degree at most $N$.
For prime $P$, let $j$ be the transcendence degree over $K$ of the
fraction field of $S/P$. Its codimension is $v-j$. Define $D(P)$
and $\mu(P,x)$ as $j!$ times the coefficients of $N^j$ in the
respective eventual polynomials.

\paragraph{Existence of the weights.}
Use the monomial order by total degree with lexicographic tiebreak.
For $H$, omit the monomial ideal of highest terms of nonzero elements
of $I$ and count the remaining monomials up to degree $N$.
For $L$, translate $x$ to zero, omit the ideal of lowest terms and
count degrees below $N$. The retained monomials give bases. For
independence take the extreme term of a relation. Terms in
$\mathfrak m_0^N$ cannot affect a lowest term of degree less than $N$.
For spanning cancel successively the offending extreme terms, working
modulo $\mathfrak m_0^N$ in the local case. Within the truncation
there are only finitely many monomials.

Each monomial ideal has finitely many generators. Otherwise one could
choose an infinite sequence of exponent vectors with none above an
earlier one coordinatewise. Successively extracting nondecreasing
subsequences in each coordinate contradicts this. Lifting highest-term
generators and doing the same reduction also proves finite generation
of arbitrary ideals. Increasing ideal chains stabilize by applying
finite generation to their union. Inclusion-exclusion over monomial
generators now gives eventual polynomials for both counts. For each
intersection subtract the degree of the least common multiple from
the degree cutoff.

We have $L_I(x,N)\le H_I(N-1)$ by translation.
For a prime $P$, $H_P(N)$ has order $N^j$. A maximal algebraically
independent subset of the coordinate residues gives the lower bound.
The fraction field is a finite extension of the rational function
field in these $j$ residues. In a field basis containing $1$, represent
multiplication by the coordinate residues by matrices over that
rational function field. Clear their entries by one polynomial
denominator $h$. Multiplying all products of at most $N$ generators
by $h^N$ gives vectors of polynomials of degree $O(N)$ in $j$
variables, proving the upper bound. This includes $j=0$.
Thus $D(P)>0$, $\mu(P,x)\ge0$ and $\mu(P,x)=0$ off the variety,
since an element nonzero at $x$ is a unit modulo $\mathfrak m_x^N$.
For the zero prime both weights equal one, by the monomial counts.

\paragraph{One cut.}
For $j\ge1$ and $f\notin P$ of degree $D_f$, there is a finite list
of primes $P_i$ of dimension $j-1$ containing $P+(f)$, with repetitions
allowed, such that simultaneously
\begin{equation}\label{eq:local}
 \sum_i D(P_i)\le D_fD(P),\qquad
 \sum_i\mu(P_i,x)\ge(\ord_x f)\mu(P,x)\quad\text{for all }x .
\end{equation}
Start at $I=P+(f)$, with an empty list for the unit ideal. At a proper
nonprime ideal take $u,w\notin I$ with $uw\in I$ and split into
$I+(u)$ and $(I:u)=\{g:gu\in I\}$. Both are strictly larger. The
binary tree is finite, since an infinite finitely branching tree has
an infinite path, contradicting stabilization. At each split,
\begin{align*}
 H_I(N)&\ge H_{I+(u)}(N)+H_{(I:u)}(N-\deg u),\\
 L_I(x,N)&\le L_{I+(u)}(x,N)+L_{(I:u)}(x,N).
\end{align*}
Indeed multiplication by $u$ embeds $S/(I:u)$ into $S/I$ with
quotient $S/(I+(u))$. For the first bound account for the degree
shift in the kernel of the quotient map. For the second, after local
truncation the multiplication map still surjects onto that kernel,
which suffices.

At the root, multiplication by $f$ is injective modulo $P$. Locally
the image of multiplication by $f$ after truncation factors through
$S/(P+\mathfrak m_x^{N-t})$ for $t=\ord_x f$. Hence for large $N$,
\begin{align*}
 H_{P+(f)}(N)&\le H_P(N)-H_P(N-D_f),\\
 L_{P+(f)}(x,N)&\ge L_P(x,N)-L_P(x,N-t).
\end{align*}
The first inequality and the tree show that all prime leaves have
dimension at most $j-1$. Compare coefficients of $N^{j-1}$ in the
two chains of bounds and multiply by $(j-1)!$. Fixed degree shifts
on the leaves do not change these leading coefficients. Leaves of
smaller dimension contribute zero. This proves \eqref{eq:local}.

\paragraph{The grid.}
For every prime of dimension $j$,
\begin{equation}\label{eq:grid}
                     \sum_{x\in E^v}\mu(P,x)\le q^j D(P).
\end{equation}
The powers $\mathfrak m_x^N$ for distinct grid points are pairwise
comaximal. Modulo their intersection every polynomial has a
representative of degree at most $q(N-1)+v(q-1)$. Indeed let
$h_i=\prod_{c\in E}(z_i-c)$. If a monomial $z^\beta$ has
$\sum_i\lfloor\beta_i/q\rfloor\ge N$, choose integers $c_i\ge0$
with $\sum_i c_i=N$ and $qc_i\le\beta_i$. Subtract
$z^{\beta-qc}\prod_i h_i^{c_i}$, which vanishes to order at least
$N$ on the grid, to reduce the degree. Remaining monomials satisfy
the bound. The Chinese remainder map onto the direct sum of
$S/(P+\mathfrak m_x^N)$ is therefore onto even on these representatives
and factors through their image modulo $P$. This gives
$\sum_x L_P(x,N)\le H_P(q(N-1)+v(q-1))$. Compare the top coefficients.

\paragraph{Iteration.}
Start with the zero prime and at each node of codimension less than $p$
choose the polynomial from the hypothesis of Lemma~\ref{lem:cut}.
Apply \eqref{eq:local} to form the next list. After $p$ rounds total
degree is at most $D_0^p$ and each point of $\mathcal B$ carries local
weight at least $U^p$. All final dimensions equal $v-p$. Summing
\eqref{eq:grid} gives $|\mathcal B|U^p\le q^{v-p}D_0^p$, as required.
\hfill$\square$

\end{document}